\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Positive growth and exact powers in virtually nilpotent groups},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\Z}{\mathbb Z}

\newcommand{\A}{\widehat A}
\newcommand{\B}{\mathcal B}
\newcommand{\Ncov}{\mathcal N}
\newcommand{\Lie}{\mathfrak u}
\newcommand{\grprod}{*_{\infty}}
\DeclareMathOperator{\dist}{dist}

\begin{document}

\title[Positive growth and exact powers]{Positive growth and exact powers in virtually nilpotent groups}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 27, 2026}
\thanks{\textbf{AI disclosure.} OpenAI Codex generated this entire paper under the contributor's supervision, including the mathematical arguments, all proofs and the \LaTeX{} source.
It also carried out the literature search and proof checks.}

\begin{abstract}
    We count products of exactly $n$ letters from an arbitrary nonempty finite subset of a virtually nilpotent group.
    The count has a positive leading coefficient and a power saving in the remainder.
    We determine up to constants how many left translates of the $h$th power cover the $n$th power for all $n\ge h\ge1$, settling the asymmetric case raised by Biswas.
    We also obtain asymptotic formulas for directed balls and for endpoints of walks of prescribed length in transitive graphs of near polynomial growth with equal in-degree and out-degree.
    This sharpens Trofimov's bounds, which already imply the lower bound in Grigorchuk's Problem 4 for cancellative semigroups.
\end{abstract}

\subjclass[2020]{Primary 20F69, 20M05. Secondary 20F18, 05C25, 11P70}
\keywords{Cancellative semigroup, polynomial growth, virtually nilpotent group, exact product set, asymptotic approximate group}
\maketitle

\section{Introduction}

How much does one lose by forbidding inverse letters in a word ball?
Even in the integers a positive interval can have the identity at one end, so that it contains no nontrivial symmetric ball about the identity.
There is a second issue if one prescribes the word length.
For the two standard basis vectors in $\Z^2$ the products of length at most $n$ form a triangle of lattice points, whereas those of length exactly $n$ form just one edge.

Let $S$ be a semigroup with a finite nonempty generating set.
Write $\gamma_S(n)$ for the number of elements represented by nonempty words of length at most $n$.
Grigorchuk \cite[pp.~6--7, Problem~4]{Gr2026Gap} asks whether the existence of a finite limit $d$ of $\log\gamma_S(n)/\log n$ implies a uniform lower bound by a positive multiple of $n^d$ when $S$ is cancellative on both sides.
Trofimov \cite[Remark~2, pp.~390--391]{Tr2003} already states the requisite two-sided bound for directed graphs, indicating how to deduce it from his Theorem~2 and the work of Grigorchuk \cite{Gr1988}.
Indeed the directed Cayley graph of the group of left quotients has equal in-degree and out-degree, and its forward ball at the identity counts the semigroup words up to the possible addition of the identity.
We include a short proof of the bound and strengthen it to an asymptotic formula.
Following \cite{Tr2003}, we say a growth function is \emph{near polynomial} if it is bounded by a fixed polynomial on some unbounded sequence of positive integers.

\begin{theorem}\label{th:semigroup}
    Let $S$ be a finitely generated cancellative semigroup of near polynomial growth.
    Let $d$ be the degree of polynomial growth of its group of left quotients.
    There are $c>0$ and $\eta>0$ such that
    $$
        \gamma_S(n)=c n^d+O(n^{d-\eta}).
    $$
    In particular, $\gamma_S(n)\ge c_0 n^d$ for some $c_0>0$ and every $n\ge1$.
\end{theorem}

For polynomially bounded growth, the existence and virtual nilpotence of the group of quotients are due to Grigorchuk \cite{Gr1988}, as recalled in \cite[p.~6]{Gr2026Gap}.
The near polynomial extension is recorded in \cite[Remark~3]{Tr2003}.
Section~\ref{sec:positive} gives the deduction from Trofimov's graph theorem and the counting argument for the lower bound.

For the other results fix a nonempty finite subset $A$ of a group and put $G=\langle A\rangle$, with generation understood in the group sense.
Write $A^0=\{1\}$ and let $A^n$ denote the set of products of exactly $n$ elements of $A$.
The number
$$
    \Ncov_A(n,h)=\min\{|X|:X\subset G,\ A^n\subset XA^h\}
$$
measures the cost of covering by left translates.
Suppose that $G$ is virtually nilpotent, and denote its growth degree by $b$.
Define
\begin{equation}\label{eq:drop}
    d_A=
    \begin{cases}
        b-1 &\text{if some homomorphism $G\to\Z$ takes every $a\in A$ to $1$,}\\
        b &\text{otherwise.}
    \end{cases}
\end{equation}

\begin{theorem}\label{th:cover}
    For every such $A$,
    $$
        |A^n|\asymp_A n^{d_A},\qquad
        \Ncov_A(n,h)\asymp_A (n/h)^{d_A}\quad(n\ge h\ge1).
    $$
    The same estimate holds for right translates.
\end{theorem}

In particular, for each fixed integer $r\ge2$ the sets $A^{rh}$ admit covers by boundedly many left translates of $A^h$.
This is the asymptotic approximate group property in the sense of Nathanson, in the notation of \cite[Definition~1.2]{Bi2026}.
Biswas proves it for symmetric finite sets and for finite sets generating their group as a semigroup \cite[Theorems~1.3 and 1.5]{Bi2026}.
Theorem~\ref{th:cover} answers the question left in Section~9 of that paper.
For abelian groups see also the quantitative estimates of Biswas and Yatsyna \cite[Theorems~1.5 and 1.6]{BiYa2026}.
Our constants may depend on the set $A$.

To keep the lengths separate, consider the group
\begin{equation}\label{eq:marked}
    \Gamma=\langle\A\rangle\le G\times\Z,\qquad
    \A=\{(a,1):a\in A\}.
\end{equation}
Let $s$ be the nilpotency class of a torsion-free nilpotent normal subgroup of finite index in $\Gamma$.
Such a subgroup exists, and $s\ge1$ since $\Gamma$ maps onto $\Z$.
Put
\begin{equation}\label{eq:beta}
    \beta=
    \begin{cases}
        1 &\text{if $s\le2$ or $\Gamma$ is nilpotent,}\\
        2/3 &\text{otherwise,}
    \end{cases}
    \qquad \eta=\beta/s.
\end{equation}

\begin{theorem}\label{th:asymptotic}
    If $G$ is virtually nilpotent, then for some $c_A>0$,
    $$
        |A^n|=c_A n^{d_A}+O_A(n^{d_A-\eta}).
    $$
    The same coefficient works in every residue class of $n$.
\end{theorem}

We give a volume formula for $c_A$ in Section~\ref{sec:count}.
Adjoining the identity to $A$ makes $d_A=b$ in \eqref{eq:drop} and turns exact powers into positive balls.
Theorem~\ref{th:semigroup} will follow by this specialization.

The symmetric case belongs to the theory of asymptotic shapes of word balls initiated by Pansu.
We use the coordinates described by Breuillard \cite{Br2012} and Breuillard and Le Donne \cite{BrLeDo2012}.
For quantitative results on symmetric balls see \cite[Corollary~8.1]{BrLeDo2012} and Bodart \cite[Theorem~5 and Section~2.3]{Bo2025Geod}.
Our estimates concern arbitrary alphabets and make no claim to optimal remainders for symmetric balls.
We use Bodart's decomposition into cycles of a finite Schreier graph in one direction.
For the reverse approximation we preserve the first two layers when shortening a path and use positive connecting words.
A common translate converts metric approximation into a lattice count on the prescribed level.
This also gives an interior point criterion of the kind suggested in \cite[Section~9]{Bi2026}.
In Section~\ref{sec:graphs} we obtain asymptotic formulas in the full setting of Trofimov's Theorem~2, for both forward balls and endpoints of walks of prescribed length.

\section{Positive balls and a common translate}\label{sec:positive}

In this section $U$ is a finite nonempty generating set of a group $L$.
We write $|g|_U$ for the word length with inverses allowed and $B_U(r)$ for the corresponding ball.
Put
$$
    P_j=(U\cup\{1\})^j,\quad b_j=|P_j|,\quad
    \Delta_j=b_{j+1}-b_j,\quad v(r)=|B_U(r)|.
$$
The following form of the Coulhon--Saloff-Coste argument uses the volume of the ambient group.
For a semigroup version of the isoperimetric inequality see \cite[Section~1.3]{DA2009}.

\begin{lemma}\label{lem:boundary}
    For $|g|_U\le r$ we have
    $$
        |gP_j\setminus P_j|\le r\Delta_j,\qquad
        |P_jg\setminus P_j|\le r\Delta_j.
    $$
    If $v(r)>2b_j$ and $r\ge1$, then $\Delta_j>b_j/(2r)$.
\end{lemma}

\begin{proof}
    For a generator $a$, both $aP_j$ and $P_ja$ lie in $P_{j+1}$.
    Translating by $a^{-1}$ and using equality of cardinalities gives the same bounds for the inverse.
    The triangle inequality for the cardinality of symmetric differences now gives the first two assertions, since each one-sided difference has half that cardinality.
    Counting pairs in $P_j\times P_j$ gives
    $$
        b_j^2=\sum_{g\in L}|gP_j\cap P_j|\ge v(r)(b_j-r\Delta_j).
    $$
    Indeed each pair $(x,y)$ specifies just one element $g=yx^{-1}$.
    This proves the last assertion.
\end{proof}

\begin{proposition}\label{prop:rough}
    Suppose that $L$ is virtually nilpotent of growth degree $D$.
    Then $b_j\asymp (j+1)^D$.
    Moreover, for some integer $C$ and every $m\ge1$ there is $t_m\in P_{Cm}$ with
    \begin{equation}\label{eq:both}
        B_U(m)t_m B_U(m)\subset P_{Cm}.
    \end{equation}
\end{proposition}

\begin{proof}
    The Bass--Guivarc'h estimates give $v(r)\asymp (r+1)^D$.
    Suppose first that $D>0$, and choose $c>0$ with $v(r)\ge c r^D$ for $r\ge1$.
    Applying Lemma~\ref{lem:boundary} with $r=\lceil(3b_j/c)^{1/D}\rceil$ gives
    $$
        \Delta_j\gg b_j^{1-1/D}.
    $$
    As $b_{j+1}\le(1+|U|)b_j$, the mean value theorem gives
    $$
        b_{j+1}^{1/D}-b_j^{1/D}
        \ge D^{-1}b_{j+1}^{1/D-1}\Delta_j\gg1.
    $$
    Summing proves the lower bound.
    The upper bound follows from $P_j\subset B_U(j)$, and for $D=0$ both bounds are immediate.

    For any integer $k\ge1$ choose $k\le j<2k$ with $\Delta_j\le b_{2k}/k$.
    With $F=P_j$, the estimates just proved give a constant $M\ge1$ independent of $k$ such that
    $$
        \Delta_j\le M|F|/k,\qquad |FF|\le M|F|.
    $$
    Some $t\in FF$ admits at least $|F|/M$ factorizations $t=uv$ in $F$.
    In this family all first factors are distinct, and so are all second factors.
    For fixed $g,h\in B_U(m)$ at most $m\Delta_j$ factorizations fail $gu\in F$ and at most $m\Delta_j$ fail $vh\in F$.
    Take $k=\lceil 3M^2m\rceil$.
    At least one factorization survives both tests.
    Hence $gth\in FF\subset P_{4k}$.
    The factorization can depend on $g,h$, while $t$ was fixed before either was chosen.
\end{proof}

\begin{proof}[Lower bound in Theorem~\ref{th:semigroup}]
    We first check the Ore condition.
    For $x,y\in S$, the sets $Sx$ and $Sy$ must intersect.
    Otherwise distinct words of a common length $k$ in $x,y$ would have distinct values, by cancelling their common suffix and using disjointness at the last differing letter.
    This would give at least $2^k$ elements at radius $Lk$ for every $k$, with $L$ the larger of two fixed lengths for $x,y$, contradicting the hypothesis by monotonicity.
    Ore's theorem therefore embeds $S$ in its group of left quotients.
    The generators of $S$ generate that group.

    Discard the identity from the alphabet for the directed Cayley graph of the group, taking the trivial group separately.
    The underlying graph is connected, both degrees coincide and the forward ball has size at most $1+\gamma_S(n)$.
    Trofimov's Theorem~2 \cite{Tr2003} gives polynomial growth of the underlying graph, so the group is virtually nilpotent by Gromov's theorem.
    Allowing the empty word changes the count by at most one, so Proposition~\ref{prop:rough} gives $\gamma_S(n)\asymp n^d$.
    For $d=0$ use also $\gamma_S(n)\ge1$.
    Reducing the lower constant handles every small radius.
    Conversely, a finite logarithmic growth exponent implies a polynomial upper bound, and the two-sided estimate identifies that exponent with $d$.
\end{proof}

\section{Covering at a fixed length}\label{sec:cover}

Return to $\Gamma$ in \eqref{eq:marked}.
Write $\ell$ for projection onto $\Z$, $K_0=\ker\ell$, $B(r)=B_{\A}(r)$ and $D$ for the growth degree of $\Gamma$.
Then
\begin{equation}\label{eq:degree}
    D-1=d_A.
\end{equation}
Indeed, if projection onto $G$ is injective, its inverse defines the homomorphism in \eqref{eq:drop}, and conversely such a homomorphism makes $\Gamma$ its graph.
Otherwise $\Gamma$ contains $\{1\}\times k\Z$ for some $k>0$.
Since it projects onto $G$, it has finite index in $G\times\Z$ and $D=b+1$.

For $F_n=\bigcup_{j=0}^n\A^j$ we have
$$
    |F_n|=\sum_{j=0}^n |A^j|\asymp(n+1)^D
$$
by Proposition~\ref{prop:rough}.
Right multiplication by a fixed letter shows that $|A^j|$ is nondecreasing.
Using $|F_n|\le(n+1)|A^n|$ and $(n+1)|A^n|\le|F_{2n}|$ proves the first assertion of Theorem~\ref{th:cover}.

We need the size of a ball in $K_0$ for the metric inherited from $\Gamma$.
Putting $\B(m)=K_0\cap B(m)$ and $V(m)=|\B(m)|$, we obtain
\begin{equation}\label{eq:kernel}
    V(m)\asymp(m+1)^{D-1}.
\end{equation}
Indeed, for $a\in\A$ the sets $\B(m)a^i$, $0\le i\le m$, are disjoint subsets of $B(2m)$.
Conversely, $g\in B(m)$ is determined by $ga^{-\ell(g)}\in\B(2m)$ and the integer $\ell(g)\in[-m,m]$.
This gives the lower estimate at $2m$ and hence at all radii.

\begin{lemma}\label{lem:level}
    There is $\alpha>0$ such that for every $h\ge1$ one can choose $y_h\in\A^h$ satisfying
    $$
        g y_h g'\in\A^h\quad
        \text{if }g,g'\in B(\lfloor\alpha h\rfloor),\quad\ell(g)+\ell(g')=0.
    $$
\end{lemma}

\begin{proof}
    Apply \eqref{eq:both} in $\Gamma$ and set $m=\lfloor h/(2C)\rfloor$.
    For $m=0$ take any $y_h$.
    Otherwise put $y_h=t_m w t_m$, where $w$ is any positive word of length $h-2\ell(t_m)$, possibly empty.
    Both $gt_m$ and $t_mg'$ are positive products, allowing the identity.
    Every positive word has length equal to its height, so the resulting product has the required length.
\end{proof}

\begin{proof}[Proof of the covering assertions in Theorem~\ref{th:cover}]
    More generally let $E$ be any finite nonempty subset of a single level of $\ell$ of diameter $R$ for the left invariant word metric.
    We cover $E$ by $O_A((1+R/h)^{D-1})$ left translates of $\A^h$.
    Put $k=\lfloor\alpha h\rfloor$ as in Lemma~\ref{lem:level}.
    The diameter of $Ey_h^{-1}$ is at most $R+2h$ by the triangle inequality for word length.
    Take a maximal subset $Z$ of $Ey_h^{-1}$ with mutual distances greater than $k$.
    For $u=\lfloor k/2\rfloor$, the sets $z\B(u)$, $z\in Z$, are pairwise disjoint.
    After left multiplication by $z_0^{-1}$ for one $z_0\in Z$, they all lie in $\B(R+2h+u)$.
    Thus \eqref{eq:kernel} yields
    $$
        |Z|\le\frac{V(R+2h+u)}{V(u)}\ll_A (1+R/h)^{D-1}.
    $$
    Here $u+1\gg_A h$ also for small $h$.
    Maximality and Lemma~\ref{lem:level} give
    $$
        E\subset Z\B(k)y_h\subset Z\A^h.
    $$
    Apply this with $E=\A^n$ and $R\le2n$, and project onto $G$.
    The reverse inequality follows by dividing $|A^n|$ by $|A^h|$.
    Applying the left translate estimate to $A^{-1}$ and inverting gives the right translate estimate, since \eqref{eq:drop} is unchanged.
\end{proof}

Two consequences put the covering assertion in context.

\begin{corollary}\label{cor:converse}
    For a nonempty finite subset $A$ of any group the following are equivalent.
    \begin{enumerate}
        \item $\langle A\rangle$ is virtually nilpotent.
        \item For every integer $r\ge2$ the numbers $\Ncov_A(rh,h)$ are bounded as $h$ varies.
        \item $|A^{2h}|\le C|A^h|$ for all sufficiently large $h$.
        \item $|A^h|$ is bounded by a fixed polynomial for infinitely many $h$.
    \end{enumerate}
\end{corollary}

\begin{proof}
    The first two implications follow by covering and counting.
    Iteration and monotonicity give the third implication.
    Finally $\gamma_S(h)\le h|A^h|$ for the semigroup $S$ generated by $A$.
    Thus the fourth condition implies near polynomial growth, and the preceding proof gives virtual nilpotence of the group of left quotients.
    Its group of left quotients identifies with $\langle A\rangle$, since the map extending the inclusion is onto and a fraction $x^{-1}y$ mapping to $1$ has $x=y$.
    For the necessity of virtual nilpotence under the covering assumption see already Biswas and Moens \cite[Section~5]{BiMo2019}.
\end{proof}

\begin{corollary}
    Let $M$ be a submonoid of a group and let $A$ be a nonempty finite subset of its normalizer with $\langle A\rangle$ virtually nilpotent.
    For $n\ge h\ge1$, the set $(AM)^n$ is covered by $O_A((n/h)^{d_A})$ left translates of $(AM)^h$.
\end{corollary}

\begin{proof}
    Normalization gives $(AM)^j=A^jM$ for $j\ge1$.
    Multiply the cover in Theorem~\ref{th:cover} on the right by $M$.
    This removes the additional restrictions on $A$ in \cite[Theorem~1.6 and Remark~7.5]{Bi2026}.
\end{proof}

\section{Return words and their coordinates}\label{sec:returns}

We now count points without subtracting two successive asymptotic formulas.
Fix a torsion-free nilpotent normal subgroup $H$ of index $f$ in $\Gamma$, and let $Q=\Gamma/H$.
One may take the normal core of a torsion-free nilpotent subgroup of finite index.
Write
$$
    \ell(H)=q\Z,\qquad H_0=H\cap K_0,\qquad R_j=\A^j\cap H.
$$
Here $q\ge1$, and $R_j$ can be nonempty only if $q$ divides $j$.
The image of $\A$ generates the finite group $Q$ as a monoid.
For each $x\in Q$ fix a positive representative $r_x$ of height $l_x$, with $r_1=1$, and a positive word of length $l'_x$ representing $x^{-1}$ in $Q$.

\begin{lemma}\label{lem:period}
    Every sufficiently large multiple of $q$ is a return length, that is, $R_j\ne\varnothing$ for all such $j$.
    For each $n$ exactly $f/q$ states $x$ satisfy $l_x\equiv n\bmod q$.
    For such a state and $n\ge l_x$,
    \begin{equation}\label{eq:squeeze}
        |R_{n-l_x}|\le|\A^n\cap H r_x|\le |R_{n+l'_x}|.
    \end{equation}
    The other states contribute nothing.
\end{lemma}

\begin{proof}
    Let $e$ be the greatest common divisor of the nonzero return lengths, which exist by finiteness of $Q$.
    Two positive words reaching the same state have lengths congruent modulo $e$, as one can append the same return path.
    Length modulo $e$ therefore gives a homomorphism on $Q$.
    Its pullback agrees with $\ell$ modulo $e$ on the generators of $\Gamma$, so $e$ divides $q$.
    The reverse divisibility follows from $R_j\subset H$.
    A finite selection of return lengths already has greatest common divisor $q$.
    Dividing these lengths by $q$, their nonnegative combinations attain every residue modulo the first one, and hence all sufficiently large integers.
    This proves the first assertion by concatenation.

    The map $Q\to\Z/q\Z$ induced by $\ell$ is onto, which proves the assertion about the states.
    For the lower bound in \eqref{eq:squeeze} append $r_x$ to a return word.
    For the upper bound append the fixed word of length $l'_x$ to a word ending at $x$.
    Both multiplications are injective.
\end{proof}

We will use the following exact-length form of the common translate.

\begin{lemma}\label{lem:returntranslate}
    There is an integer $c_1$ divisible by $q$ such that for every $m\ge1$ there is $t_m\in R_{c_1m}$ with
    $$
        (H_0\cap B(m))t_m\subset R_{c_1m}.
    $$
\end{lemma}

\begin{proof}
    Start with the word from \eqref{eq:both} in $\Gamma$ and append a fixed return path from its state to $1$.
    The resulting word is in $H$, has length at most $Cm+\max_x l'_x$, and still becomes a positive product after left multiplication by any element of $B(m)$.
    Choose $c_1$ so large that the length still needed to reach $c_1m$ is a multiple of $q$ above the threshold in Lemma~\ref{lem:period}.
    Append a return word of this length.
    For an element of $H_0\cap B(m)$ the product remains in $H$ at height $c_1m$, as required.
\end{proof}

\subsection{Coordinates and scaling}

By the Malcev embedding and extension theorems, $H$ is a uniform lattice in a simply connected nilpotent Lie group $U$ and $\ell|_H$ extends to a real homomorphism on $U$.
Use exponential coordinates on $U$.
For its Lie algebra $\Lie$ choose complements $V_i$ in the lower central series, so that
$$
    \Lie=V_1\oplus\cdots\oplus V_s,\qquad
    \Lie^i=\bigoplus_{j\ge i}V_j,\qquad D=\sum_{i=1}^s i\dim V_i.
$$
The last equality is the Bass--Guivarc'h formula.
The extension of $\ell$ is given in these coordinates by a linear functional $\lambda$ on $V_1$, extended by zero on the other layers.
Let $L_t=\{z:\lambda(z)=t\}$.
Write $\pi_i$ for the layer projections and fix a Euclidean norm.
Put
$$
    \delta_t z=\sum_i t^i\pi_i z,\qquad
    \sigma_n(u)=\delta_{1/n}\log u.
$$
The rescaled multiplication is denoted by $*_n$, so that $\sigma_n(uv)=\sigma_n(u)*_n\sigma_n(v)$.
In particular $\sigma_n(R_n)\subset L_1$.

We recall the estimates we use from nilpotent geometry.
See \cite[Sections~2.2--2.4, Theorem~2.7 and Remark~2.10]{Br2012} and \cite[Section~2]{BrLeDo2012}.
Guivarc'h's comparison, the lattice embedding and finite index give
\begin{equation}\label{eq:norm}
    1+|u|_{\A}\asymp 1+\max_{1\le i\le s}\|\pi_i\log u\|^{1/i}
    \qquad(u\in H).
\end{equation}
We spell out the uniformity needed when the number of factors in a product varies.

\begin{lemma}\label{lem:products}
    The laws $*_n$ converge on bounded sets to the graded law $\grprod$.
    For any of these laws, products of lists with bounded sum of norms lie in a bounded set.
    Replacing factors $x_i$ by $y_i$ in such lists costs at most $C\sum_i\|x_i-y_i\|$ in Euclidean norm.
    Changing the law from $*_n$ to $\grprod$ costs $O(1/n)$ for the whole product.
    The constants depend only on a common bound for the sums of norms and on the chosen coordinates.
\end{lemma}

\begin{proof}
    In layer $i$ the Baker--Campbell--Hausdorff formula adds the two coordinates and a polynomial in lower coordinates.
    Each correction monomial contains a variable from each factor and has total weight $w\le i$, assigning weight $j$ to layer $j$.
    Rescaling multiplies it by $n^{w-i}$.
    The terms with $w=i$ give the graded law, and the difference of the two laws at $(x,y)$ is $O(\|y\|/n)$ on bounded sets.
    All these laws are uniformly Lipschitz there.

    Inducting on the layer, appending $y$ to any partial product changes the next coordinate by at most $C_i\|y\|$ once the lower layers are bounded.
    Summation gives the required bounds, also for every sublist.
    For the replacement estimate change one factor at a time between a bounded prefix and a bounded suffix.
    For the change of law compare products made by combining the first $i$ factors under $*_n$ and then appending the remaining factors under $\grprod$.
    In passing from $i-1$ to $i$, the error before the common graded suffix is $O(\|x_i\|/n)$.
    Right multiplication by that suffix is uniformly Lipschitz.
    Summing proves the claim.
\end{proof}

\section{The limit set at height one}\label{sec:shape}

Take the directed graph on $Q$ with an edge $x\to x\bar a$ for each $a\in\A$, where $\bar a$ denotes the image of $a$ in $Q$.
It is strongly connected.
For a directed simple cycle $C$ of length $p_C$ based at $x$, let $w_C$ denote its word, also viewed as an element of $\Gamma$.
Define
$$
    u_C=r_x w_C r_x^{-1}\in H,\qquad
    v_C=p_C^{-1}\pi_1\log u_C.
$$
Changing the representative conjugates $u_C$ within $H$ and leaves $v_C$ unchanged.
There are finitely many such velocities and $\lambda(v_C)=1$.
Let $K$ be the closure of the set of all products
\begin{equation}\label{eq:shape}
    (t_1v_{C_1})\grprod\cdots\grprod(t_av_{C_a}),
    \qquad t_i\ge0,\quad\sum_{i=1}^a t_i=1.
\end{equation}
This is a compact subset of $L_1$ by Lemma~\ref{lem:products}.
Collinear factors in a given direction add, so one can split any interval of time.

\begin{proposition}\label{prop:shape}
    As $n$ runs through sufficiently large multiples of $q$,
    $$
        \sup_{z\in\sigma_n(R_n)}\dist(z,K)=O(n^{-1}),\qquad
        \sup_{z\in K}\dist(z,\sigma_n(R_n))=O(n^{-\beta})
    $$
    in Euclidean distance, with $\beta$ as in \eqref{eq:beta}.
\end{proposition}

\begin{proof}[Proof of the first estimate]
    We apply Bodart's lemma \cite[Lemma~2.1]{Bo2025Geod}.
    Follow a return word to the first repeated vertex.
    In the current word $t w_C b$ the initial path $t$ is simple, and
    $$
        t w_C b=(t w_C t^{-1})(tb).
    $$
    Continue on the shorter return word $tb$.
    The process produces an ordered product of elements $t w_C t^{-1}\in H$ from a fixed finite set.
    The cycle lengths sum to $n$.
    Each such element has scaled logarithm $(p_C/n)v_C+O(n^{-2})$, since $t$ and $r_x$ represent the same state.
    Apply Lemma~\ref{lem:products} to replace these factors and pass to the graded law.
    The total error is $O(1/n)$ and the resulting point belongs to \eqref{eq:shape}.
\end{proof}

\subsection{Approximation by positive words}

We first shorten a product while keeping its first two coordinates.
This is the part of the argument related to the bounded number of pieces in the two-step case of Stoll's method, discussed in \cite[Section~1.3]{Bo2025Geod}.

\begin{lemma}\label{lem:compress}
    A product as in \eqref{eq:shape} of total time $T\le1$ can be replaced by one of the same total time with at most $M$ factors, preserving the first two layers.
    The Euclidean error is $O(T^3)$, and is zero if $s\le2$.
    The constant $M$ depends only on the list of velocities and the dimension of $V_2$, with $V_2=0$ if $s=1$.
\end{lemma}

\begin{proof}
    For horizontal factors $z_i=t_iv_{C_i}$ the first two coordinates are
    $$
        \sum_i z_i,\qquad \frac12\sum_{i<j}[z_i,z_j]_{\rm gr},
    $$
    where the bracket is in the graded algebra.
    Fix one cycle type and hold all other times fixed.
    The part of the second sum involving this type is linear in its times because its velocity brackets to zero with itself.
    Dividing by the total time of this type, when positive, gives a convex combination of vectors in $V_2$.
    By Carathéodory's theorem we may redistribute that time among at most $1+\dim V_2$ of its old positions, keeping both coordinates.
    Repeat for each type, dropping zero times.
    This gives the asserted bound on the number of factors.
    For $T>0$ divide all times by $T$ and use Lemma~\ref{lem:products}.
    Since $\delta_T$ is an automorphism of the graded law, all coordinates of weight $i\ge3$ in both products are $O(T^i)$.
\end{proof}

\begin{proof}[Proof of the second estimate of Proposition~\ref{prop:shape} for general $\Gamma$]
    Split a product in \eqref{eq:shape} into $J$ intervals of time $1/J$ and apply Lemma~\ref{lem:compress} in each interval.
    The error for the whole product is $O(J^{-2})$ by Lemma~\ref{lem:products}, since the norms of the interval products are $O(1/J)$.
    The error vanishes for $s\le2$.
    We have reduced to $a\le MJ$ pieces.

    For each cycle based at $x$, take the path given by $r_x$ and the fixed return path of length $l'_x$.
    Denote the latter word by $b_x$.
    Let $L$ be the sum of the lengths of these pairs of paths over all $a$ pieces, counted with multiplicity.
    Then $L=O(J)$ and $q\mid L$.
    Fix a positive multiple $N_0$ of $q$ above the threshold in Lemma~\ref{lem:period}.
    For $n>L+N_0$ replace each piece of time $t_i$ and cycle $C=C_i$ by the return word
    $$
        r_x w_C^{k_i} b_x,\qquad
        k_i=\left\lfloor\frac{(n-L-N_0)t_i}{p_C}\right\rfloor.
    $$
    The unused length lies between $N_0$ and $N_0+\sum_i p_{C_i}$ and is divisible by $q$.
    Append one return word of this length.
    The resulting word represents an element of $R_n$.

    To estimate the error, write each piece in $H$ as $u_C^{k_i}(r_x b_x)$.
    The connectors $r_x b_x$ have scaled norm $O(1/n)$ each.
    The final word of length $O(J)$ has scaled norm $O(J/n)$ for $J\le n$ by \eqref{eq:norm}.
    Moreover,
    $$
        \sigma_n(u_C^{k_i})=(k_i p_C/n)v_C+O(k_i/n^2),\qquad
        \sum_i |t_i-k_i p_{C_i}/n|=O(J/n).
    $$
    Lemma~\ref{lem:products} thus bounds the additional error by $O(J/n)$.
    Take $J=1$ for $s\le2$ and $J=\lceil n^{1/3}\rceil$ otherwise.
    The bounds are independent of the original number of pieces, so they pass to the closure.
\end{proof}

\subsection{The improvement for nilpotent groups}

When $\Gamma$ is nilpotent, we can follow the path in \eqref{eq:shape} one letter at a time.
The following argument allows torsion in $\Gamma$.

\begin{proof}[Proof of the remaining case of Proposition~\ref{prop:shape}]
    Conjugation by any $g\in\Gamma$ acts trivially on $V_1$.
    Indeed the action on the real abelianization of $H$ has finite order since a power of $g$ lies in $H$.
    It is also unipotent, as repeated application of the action minus the identity to the image of $h\in H$ gives the images of iterated commutators with $g$.
    These vanish by nilpotence.

    The homomorphism $\pi_1\log$ on $H$ therefore extends to a homomorphism $\phi:\Gamma\to V_1$ by the formula
    $$
        \phi(g)=\frac1f\sum_{x\in Q}\pi_1\log(r_x g r_{x\bar g}^{-1}).
    $$
    Multiplication permutes the indices in the second part of the sum for a product, proving additivity.
    The preceding observation gives agreement on $H$.
    Hence $v_C$ is the average of $\phi(a)$ over the letters in $w_C$.

    In a product in \eqref{eq:shape}, distribute the velocity at each time among the letters according to these averages.
    For the $i$th interval of length $1/n$, let $p_{i,a}$ be the resulting fractions of time, summing to one.
    Choose letters $a_i$ so that for every prefix $j$ and letter $a$ the discrepancy
    $$
        \sum_{i\le j}p_{i,a}-|\{i\le j:a_i=a\}|
    $$
    is bounded independently of $n$.
    Indeed, add the current fractions to the previous discrepancies and subtract one from a largest entry by choosing its letter.
    Before subtraction the entries sum to one, so after subtraction every entry stays above $-1$ and their sum is zero.
    This bounds them above as well.

    We may arrange that the word ends at the identity of $Q$ by changing a bounded number of final letters.
    Reserve a fixed number $L_*$ of positions with $L_*\ge N_0+\max_x l'_x$.
    After the first $n-L_*$ letters at state $x$, append $b_x$ and then a return word of length $L_*-l'_x$.
    This length is divisible by $q$ since $q\mid n$ and the path ending with $b_x$ returns to the identity.
    This change preserves bounded discrepancy.

    Write $x_i$ for the successive states, with $x_0=x_n=1$, and $h_i=r_{x_{i-1}}a_i r_{x_i}^{-1}\in H$.
    The product of the $h_i$ is the word just constructed.
    Let $z_i$ be the graded product on the $i$th time interval of the original path.
    It has norm $O(1/n)$ and coordinates of weight at least two of size $O(n^{-2})$.
    Set
    $$
        d_j=\sum_{i\le j}\pi_1(\sigma_n(h_i)-z_i).
    $$
    The terms from the representatives telescope under $\phi$, and the discrepancy bound gives $\|d_j\|=O(1/n)$.
    Consequently
    $$
        \sigma_n(h_i)=(-d_{i-1})\grprod z_i\grprod d_i+O(n^{-2}).
    $$
    The first layers agree by definition, and all higher coordinates on both sides are $O(n^{-2})$.
    In the graded product the intermediate corrections cancel.
    Lemma~\ref{lem:products} bounds the total error, including the final $d_n$ and the change of law, by $O(1/n)$.
    Again the estimate passes to the closure.
\end{proof}

\section{Counting points on a level}\label{sec:count}

Put $d=D-1$ and let $U_0=\exp L_0$.
Then $H_0$ is a uniform lattice in $U_0$.
Indeed, writing $u\in U_0$ as $hf$ with $h\in H$ and $f$ in a fixed bounded fundamental domain for $H$ leaves only finitely many possible heights for $h$.
At each such height write $h=h_0 h'$ with $h_0\in H_0$ and $h'$ fixed.
Thus $h'f$ ranges over a bounded subset of $U_0$.

Take a bounded measurable fundamental domain $F$ for left translation by $H_0$ on $U_0$, assigning boundary points to give a partition.
Normalize Lebesgue measure on $L_0$ so that $\log F$ has volume one, and use the same measure on each parallel affine space.
Write $\mu$ for this measure on $L_1$.
Left translations between levels preserve these measures, since in coordinates splitting off $\lambda$ in the first layer their Jacobians are triangular with diagonal entries one.
The map $\delta_{1/n}:L_n\to L_1$ has Jacobian $n^{-d}$, since it omits one direction of weight one.
In particular, for $q\mid n$ the cells
$$
    \sigma_n(hF),\qquad h\in H,\quad\ell(h)=n,
$$
partition $L_1$ and have measure $n^{-d}$.
In dimension zero we use unit mass on the singleton.

For $\epsilon\ge0$ denote the closed $\epsilon$-neighborhood of $K$ within $L_1$ by $K_\epsilon$.
We first compare two counts, with all neighborhoods measured before translating lattice points.

\begin{lemma}\label{lem:cells}
    Write $a_n=|R_n|$.
    For sufficiently large multiples $n$ of $q$ and $0\le\epsilon\le1$,
    \begin{align}
        n^{-d}a_n&\le\mu(K_{C/n}),\label{eq:outer}\\
        \mu(K_\epsilon)&\le n^{-d}a_{n+c_1m},\qquad
        m=\left\lceil C' n(\epsilon+n^{-\beta})^{1/s}\right\rceil .
        \label{eq:inner}
    \end{align}
    Here $C,C'$ are fixed and $c_1$ is as in Lemma~\ref{lem:returntranslate}.
\end{lemma}

\begin{proof}
    For $p\in R_n$, the cell $\sigma_n(pF)$ is within $O(1/n)$ of $\sigma_n(p)$ by boundedness of $F$ and Lemma~\ref{lem:products}.
    Proposition~\ref{prop:shape} gives \eqref{eq:outer}.

    Conversely, let $z=\sigma_n(hf)\in K_\epsilon$ with $f\in F$ and $\ell(h)=n$.
    By Proposition~\ref{prop:shape} choose $p\in R_n$ with
    $$
        \|z-\sigma_n(p)\|\le\epsilon+O(n^{-\beta}).
    $$
    Since $\sigma_n(p^{-1}h)=(-\sigma_n(p))*_n z *_n(-\sigma_n(f))$, we have
    $$
        \|\sigma_n(p^{-1}h)\|\ll\epsilon+n^{-\beta}.
    $$
    Formula \eqref{eq:norm} shows that $p^{-1}h\in H_0\cap B(m)$ for the stated $m$.
    Indeed the $i$th coordinate before scaling is $O(n^i(\epsilon+n^{-\beta}))$ and $i\le s$.
    Lemma~\ref{lem:returntranslate} now gives
    $$
        h t_m=p(p^{-1}h)t_m\in R_{n+c_1m}.
    $$
    The same $t_m$ works for all the cells meeting $K_\epsilon$.
    Right multiplication is injective, so there are at most $a_{n+c_1m}$ such cells.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:asymptotic}]
    First \eqref{eq:outer} implies $\limsup_{q\mid n,\ n\to\infty} n^{-d}a_n\le\mu(K)$ by compactness.
    We have $\mu(K)>0$, since otherwise \eqref{eq:squeeze} gives $|A^n|=o(n^d)$, contradicting Theorem~\ref{th:cover}.
    Fix $0<\epsilon\le1$ in \eqref{eq:inner} and let $n$ tend to infinity through multiples of $q$.
    Since $q\mid c_1$, the same upper limit applies at $n+c_1m$.
    Consequently
    $$
        \mu(K_\epsilon)\le (1+c_1 C'\epsilon^{1/s})^d\mu(K).
    $$
    Substituting $\epsilon=C/n$ in this bound and using \eqref{eq:outer} gives $a_n\le n^d(\mu(K)+O(n^{-1/s}))$.

    For the reverse bound fix a large multiple $N$ of $q$.
    Let $n$ be the largest multiple of $q$ below $N-LN^{1-\eta}$, where $L$ is a sufficiently large constant.
    In \eqref{eq:inner} take $\epsilon=0$, so $m=\lceil C'n^{1-\eta}\rceil$.
    Choose $L$ so that $N-n-c_1m$ is above the return threshold even when $\eta=1$.
    This difference is divisible by $q$.
    Appending a return word of this length gives
    $$
        a_N\ge a_{n+c_1m}\ge n^d\mu(K)
        \ge N^d\mu(K)-O(N^{d-\eta}).
    $$
    We have proved the desired estimate for the return counts without assuming monotonicity of $a_n$.
    Both indices in \eqref{eq:squeeze} differ from $n$ by bounded amounts.
    Summing that estimate over the $f/q$ admissible states proves the theorem with
    \begin{equation}\label{eq:constant}
        c_A=\frac{[\Gamma:H]}{q}\,\mu(K).
    \end{equation}
    In particular, if $d=0$ the cardinality is eventually constant.
\end{proof}

\begin{proof}[Proof of the asymptotic formula in Theorem~\ref{th:semigroup}]
    In the group of left quotients adjoin the identity to the chosen generating set and call the result $A$.
    Then $\Gamma=G\times\Z$ and $d_A=d$.
    For $d\ge1$ the possible extra element coming from the empty word is absorbed in the error term, since $\eta\le1$.
    For $d=0$ the semigroup is contained in a finite group and hence contains its identity, which occurs at some positive length.
    The two counts then agree for all large radii.
\end{proof}

\subsection{Which lattice points occur?}

In the following statement interior and distance are relative to $L_1$.
The distance to the empty set is understood to be infinite.

\begin{proposition}\label{prop:inside}
    The set $K$ is the closure of its interior and $\mu(\partial K)=0$.
    There is a constant $C_2$ such that, for every sufficiently large multiple $n$ of $q$ and $h\in H$ of height $n$,
    $$
        \dist(\sigma_n(h),L_1\setminus K)> C_2 n^{-\eta}
        \quad\Longrightarrow\quad h\in R_n.
    $$
\end{proposition}

\begin{proof}
    Fix $0<\epsilon\le1$ and take $m$ as in \eqref{eq:inner}.
    Along a subsequence of multiples of $q$, $\sigma_n(t_m)$ tends to a point $w$ with $\|w\|=O(\epsilon^{1/s})$ by \eqref{eq:norm} and $|t_m|_{\A}\le c_1m$.
    Also $n/(n+c_1m)\to\rho=(1+c_1C'\epsilon^{1/s})^{-1}$.
    The proof of Lemma~\ref{lem:cells} shows that the map
    $$
        T(z)=\delta_\rho(z\grprod w)
    $$
    sends $K_\epsilon$ into $K$.
    Indeed, for each $z=\sigma_n(hf)$ there, $\sigma_n(h)=z+O(1/n)$ while $\sigma_{n+c_1m}(ht_m)$ tends to $T(z)$ and has distance tending to zero from $K$.
    The map $T$ is a diffeomorphism of $L_1$ onto itself because $\lambda(w)=\rho^{-1}-1$.
    Hence $T(K)$ lies in the interior of $K$ and has measure $\rho^d\mu(K)$.
    As $\epsilon$ decreases to zero these maps tend uniformly to the identity on $K$ and $\rho^d\to1$.
    This proves both assertions about the boundary.

    For the lattice assertion put $m=\lceil L n^{1-\eta}\rceil$ and $j=n-c_1m$.
    For fixed $L$ and large $n$, $j$ is a positive multiple of $q$ with $j/n\to1$.
    Uniformly for $\sigma_n(h)\in K$ we have
    $$
        \|\sigma_j(ht_m^{-1})-\sigma_n(h)\|=O(m/n)
    $$
    by \eqref{eq:norm} and Lemma~\ref{lem:products}, since $n/j=1+O(m/n)$ and the dilation depends smoothly on its scale.
    Thus taking $C_2$ large enough after $L$ puts $\sigma_j(ht_m^{-1})$ in $K$.
    As in the proof of \eqref{eq:inner}, there is $p\in R_j$ with
    $$
        |p^{-1}ht_m^{-1}|_{\A}\le C_3 j^{1-\eta},
    $$
    where $C_3$ depends only on the approximation on $K$ and \eqref{eq:norm}.
    Taking $L>C_3$ gives $p^{-1}ht_m^{-1}\in H_0\cap B(m)$.
    Lemma~\ref{lem:returntranslate} yields $h\in R_n$.
\end{proof}

In an admissible state $x$ use the coordinates $\sigma_{n-l_x}(g r_x^{-1})$ for $g\in H r_x$ of height $n$.
If these lie in a fixed compact subset of the interior of $K$, the proposition gives $g r_x^{-1}\in R_{n-l_x}$ for all large $n$ and hence $g\in\A^n$.
When $1\in A$ one may take $H=H'\times\Z$ with $H'$ torsion-free nilpotent, normal and of finite index in $G$.
Choosing the first layer to split off the extra coordinate identifies $L_1$ with the graded coordinates of $H'$.
This gives the interior criterion for positive balls in $G$.

\begin{example}
    In the integer Heisenberg group with multiplication
    $$
        (x,y,z)(x',y',z')=(x+x',y+y',z+z'+xy'),
    $$
    take $A=\{(1,0,0),(0,1,0)\}$.
    The homomorphism $(x,y,z)\mapsto x+y$ accounts for the drop in degree from four to three.
    A word with $i$ letters of the first type and $j$ of the second realizes exactly $ij+1$ central coordinates.
    Indeed the coordinate counts ordered pairs with the first type preceding the second, and adjacent exchanges attain every integer between $0$ and $ij$.
    Thus
    $$
        |A^n|=\binom{n+1}{3}+n+1,\qquad
        |(A\cup\{1\})^n|=\binom{n+2}{4}+\binom{n+2}{2}.
    $$
    In exponential coordinates the central interval is shifted by $-ij/2$.
    At height one the limiting interval above $x\in[0,1]$ therefore has length $x(1-x)$, in agreement with the leading coefficient $1/6$ in \eqref{eq:constant}.
\end{example}

\section{Directed walks on transitive graphs}\label{sec:graphs}

Let $X$ be a locally finite vertex-transitive directed graph without loops or multiple edges.
Suppose that the underlying undirected graph is connected, that the in-degree and out-degree are equal and positive, and that the forward balls have near polynomial growth.
Fix a vertex $o$ and write $E_n$ for the set of endpoints of directed walks of length exactly $n$ from $o$, allowing repeated vertices.
Write $P_n^+=\bigcup_{j=0}^n E_j$.
Trofimov \cite[Theorem~2 and Remark~2]{Tr2003} gives polynomial growth of the underlying graph and states that $|P_n^+|\asymp n^b$ for its growth degree $b$.

\begin{theorem}\label{th:graph}
    There are positive constants $c_+,c_*,\theta$ such that
    $$
        |P_n^+|=c_+n^b+O(n^{b-\theta}),\qquad
        |E_n|=c_*n^e+O(n^{e-\theta}).
    $$
    Here $e=b-1$ if there exists a function $u:V(X)\to\Z$ with $u(y)=u(x)+1$ on every directed edge $(x,y)$.
    Otherwise $e=b$.
\end{theorem}

\begin{proof}
    Let $L$ be the automorphism group of the directed graph and $J$ the stabilizer of $o$.
    By \cite[Theorem~2]{Tr2003} there is an $L$-invariant partition into finite blocks such that the action on the blocks has virtually nilpotent image $G$ and finite point stabilizers.
    Write $\pi:L\to G$ for this quotient map and $J'=\pi(J)$.
    Thus $J'$ is finite and the equivariant map
    $$
        p:L/J\to G/J',\qquad gJ\mapsto\pi(g)J',
    $$
    has finite fibers, since each fiber lies in one block.
    For related quotient constructions for undirected graphs see \cite[Section~3]{TeTo2021}, \cite[Section~7]{SpTo2025} and \cite[Corollary~7.2]{TeTo2026}.

    Set $W=\{g\in L:(o,go)\text{ is an edge}\}$.
    This is a union of finitely many left cosets of $J$, and $JWJ=W$.
    Transitivity gives $E_n=W^no$.
    Also $W$ generates $L$ as a group, since $J\subset W^{-1}W$ and one can follow any undirected walk by successive right multiplication by elements of $W\cup W^{-1}$.
    Hence $A=\pi(W)$ is a finite generating set of $G$.
    The undirected ball of radius $n$ projects onto $(A\cup A^{-1}\cup\{1\})^n J'/J'$.
    Since $|J'|$ and the sizes of the fibers are bounded, $G$ has growth degree $b$.

    Let $m$ be the maximum size of $E_j\cap p^{-1}(z)$ over all $j\ge1$ and $z\in G/J'$.
    It is attained at some $j_0$ and $z_0=a_0 J'$.
    For $n>j_0$ we claim
    \begin{equation}\label{eq:fibers}
        \frac{m}{|J'|}|A^{n-j_0}|\le |E_n|\le \frac{m}{|J'|}|A^n|.
    \end{equation}
    Indeed $A^n J'=A^n$, so $E_n$ meets exactly $|A^n|/|J'|$ fibers.
    Conversely, for each $a\in A^{n-j_0}$ choose a lift in $W^{n-j_0}$.
    It sends the $m$ selected endpoints injectively into $E_n$ over $a a_0 J'$.
    The set $A^{n-j_0} a_0$ meets at least $|A^{n-j_0}|/|J'|$ left cosets, proving \eqref{eq:fibers}.

    By Theorem~\ref{th:asymptotic}, the two bounds in \eqref{eq:fibers} have the same leading coefficient $m c_A/|J'|$ and the same power saving, since $\eta\le1$.
    Repeating the argument with $W\cup J$ counts $P_n^+$ and gives degree $b$ by \eqref{eq:drop}.
    Use the smaller of the two error exponents.

    Finally a homomorphism $G\to\Z$ taking $A$ to $1$ vanishes on $J'$ and induces the indicated function on vertices.
    Conversely, given $u$, the difference $u(gx)-u(x)$ is constant in $x$ for every $g\in L$ by connectedness.
    These constants define a homomorphism on $L$ taking $W$ to $1$.
    It kills $\ker\pi$ since the orbit of $o$ under this kernel is finite.
    It therefore descends to $G$, as needed in \eqref{eq:drop}.
\end{proof}

\begin{example}
    On $\Z\times(\Z/2\Z)$ allow the three steps $(0,1)$, $(1,1)$ and $(-1,1)$.
    Projection onto $\Z$ has fibers of size two.
    At length $n$ the second coordinate is prescribed, so $|E_n|=2n+1$.
    Allowing also length $n-1$ gives $|P_n^+|=4n$ for $n\ge1$.
    Thus the maximum in \eqref{eq:fibers} can be strictly smaller than the fiber size for exact lengths.
\end{example}

\end{document}